\documentclass[11pt]{article}
\usepackage[a4paper,margin=22mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,lmodern,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\E}{\mathbb E}
\title{When does Ramsey calibration pay for itself?\\
Minimax certification of two-qubit dephasing gain}
\author{Lin Tao\\Independent Researcher\\ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
\date{Public research manuscript, Revision 2}
\begin{document}
\maketitle

\begin{abstract}
Certifying the sign of an encoding gain is a different task from reconstructing a noise spectrum. We study this distinction in a fixed two-line Gaussian dephasing model with known equal marginal spectra and a sunk Ramsey calibration bound. At equal measurement costs, direct Hahn testing attains the exact finite-budget minimax risk even against history-dependent Ramsey durations. With different per-shot prices and a deterministic hard expenditure cap, even allowing adaptive selection and early stopping, the minimax leading total cost has a sharp break-even: a Ramsey shot must cost less than \(1.602\%\) of a Hahn shot to improve the leading cost. The optimal indirect design uses two windows, at approximately \(0.4694T\) and \(T\), with roughly \(62.62\%\) of shots at the shorter window. We give a constructive least-favorable pair, a uniform Bernoulli testing proof, and an exact rational certificate of the continuous-duration optimum. The conclusions concern this ideal two-line model, not hardware wall-clock cost or process fidelity.
\end{abstract}

\section{A decision problem with a shared calibration}
Multi-qubit coherence can reveal spatial cross-correlations; the
control-filter formulation and its relation to spectroscopy are
discussed in \cite{szankowski,pazsilva}. Here the target is not the
full cross-spectrum. It is the sign of a gain at a single specified
Hahn sequence, with the same pre-existing calibration available to
both a direct strategy and an indirect one.

Take two real, jointly centered stationary Gaussian longitudinal
phase noises with two positive spectral frequencies satisfying
\(\omega_j T=\pi/3,2\pi/3\), with their conjugate negative-frequency
partners. The two marginal spectra are identical and known. Normalize
each folded line mass to yield unit single-qubit Ramsey phase
variance at time \(T\). The unknown real correlations on the two
lines are \(r_j\in[1/4,3/4]\), which ensure positive \(2\times2\)
line covariances. The law is fixed across all control settings.
Use synchronous real scalar toggling and independent trials with
binary signed differential-coherence readout. If the normalized
single-qubit weights of a setting are \(w_1,w_2\), set
\(v_j=r_j-1/2\), \(W=w_1+w_2\). The phase difference has variance
\[
 Q_D(w)=2\sum_j w_j(1-r_j)=W-2\sum_jw_jv_j,\quad
 \mu_w=\E X=a e^{-Q_D(w)/2},\quad a=0.9.
\]
The last equality follows from the Gaussian characteristic function
and the known multiplicative contrast. We observe an actual
Bernoulli bit with success probability \((1+\mu_w)/2\).

Ramsey of length \(\tau\) has squared Fourier weight
\(4\sin^2(\omega\tau/2)/\omega^2\). The Hahn toggling
at \(T/2\) gives \(16\sin^4(\omega T/4)/\omega^2\), whose ratio
to the full Ramsey weight is \(\tan^2(\omega T/4)\).
Thus \(h_1=7-4\sqrt3,\ h_2=1/3,\ H=h_1+h_2,\ D=h_2-h_1\).
The gain over either equal bare qubit is
\(G=H-Q_D(h)=2h_1v_1+2h_2v_2\), a phase-variance quantity.
The common pre-existing guarantee is \(|S|\le g/4\), where
\(S=v_1+v_2\), and does not incur an incremental cost.
We compare \(G\le-g\) and \(G\ge g\) at worst-case error \(0.05\).
These are composite hypotheses; the strip does not fix \(S\).

Write \(b=\sin^2(\pi\tau/6T)\in(0,1/4]\) for Ramsey and allow
\(b=0\) in compactness arguments only. The line responses are
\[
 w_1=4b,\quad w_2=\frac{16}{3}b(1-b),\quad
 A_w=\frac{w_2-w_1}{D},\quad B_w=\frac{2(h_2w_1-h_1w_2)}{D}.
\]
Then \(2\sum_j w_jv_j=A_wG+B_wS\); for Hahn \(A_H=1,B_H=0\).
With \(\mu_w^0=a e^{-W/2}\),
\[
 \mu_w=\mu_w^0 e^{(A_wG+B_wS)/2},\quad
 I_w=\frac{1}{4(e^W/a^2-1)},\quad
 J_w(t)=I_w(A_w+B_wt)^2 .
\]
Here \(I_w\) is the Bernoulli information at the origin for a unit
change of \(A_wG+B_wS\). In particular \(J_H=I_H\).

\section{Equal cost: an exact finite-sample comparison}
\begin{theorem}
For \(0<g\le D/2\) and every integer cap \(N\), the best worst-case
error among all policies with at most \(N\) equal-cost shots is
attained by \(N\) direct Hahn shots. The allowed competitors may
choose between Hahn and any Ramsey duration from past outcomes,
randomize, and stop before their cap.
\end{theorem}
\begin{proof}
Use the opposing physical pair \((G,S)=\pm(g,0)\). Its correlations
lie in the prescribed box because \(|v_j|=g/(2D)\le1/4\).
Its Ramsey-\(T\) covariance agrees exactly under the two signs.
Denote the two success probabilities of each setting by \(p_w^\pm\).
Along this pair, put \(\beta=(p_R^+-p_R^-)/(p_H^+-p_H^-)\). Convexity
of \(\sinh\), \(0\le A_R\le1\), and the exact Bernoulli probabilities give
\[
 0\le\beta=e^{(H-W)/2}\frac{\sinh(A_R g/2)}{\sinh(g/2)}
 \le e^{(H-W)/2}\frac{(4/3)b(1-4b)}{D}<0.30 .
\]
For the last bound use \(H<.406,D>.261\). On \(b\le1/16\) the
quadratic numerator is at most \(1/16\) and \(e^{H/2}<1.23\).
On \(b\ge1/16\) the numerator is at most \(1/12\) and
\(W\ge9/16\), so \(e^{(H-W)/2}\le 1/[1+(9/16-.406)/2]\).
Both bounds are below \(0.30\).

Set \(\gamma_R=p_R^--\beta p_H^-\). Convert a Hahn failure to a
Ramsey success with probability \(\gamma_R\), and a Hahn success
with probability \(\gamma_R+\beta\). This is a valid stochastic
map: \(p_R^-\in[.5,.95]\) gives \(\gamma_R>.2\).
Also \((H+g)/2<.27\) and \(e^{.27}<1.32<1.35\), so
\(1-p_H^-<1/6\). Thus
\(1-\gamma_R-\beta=1-p_R^--\beta(1-p_H^-)>0\).
The two simulated probabilities agree exactly under the respective
hypotheses, not just after a Gaussian approximation.
A tape of \(N\) fresh Hahn bits therefore simulates any competing
capped policy on this pair. At each recorded history consume one
bit and apply the stochastic map for the duration currently chosen,
or leave the bit unchanged for Hahn; any bounded stopping rule is
preserved. This explicit randomization is an experiment comparison
in the sense of \cite{blackwell}.

The binomial Hahn likelihood ratio is increasing in the success count.
Its randomized minimax rule for the two boundary probabilities
is an upper-tail threshold, possibly randomized at a count to
balance the two errors. This follows from the Neyman--Pearson
frontier and continuity under randomization at a tie count.
For any \(G\) in the full composite model the Hahn probability
depends only on \(G\) and is increasing in it. Thus both worst
errors of this threshold occur at the physical pair's endpoints.
The above simulation supplies a lower bound at that same pair for
any policy and the minimax Hahn threshold attains it for the full
model.
\end{proof}

\section{Unequal prices: the sharp threshold}
For this section use predetermined schedules, charge \(1\) for a
Hahn shot and fixed \(c>0\) for a Ramsey shot at any allowed duration.
Define the critical quantity
\[
 K=\min_{|t|\le1/4}\max_{0\le b\le1/4}J_b(t),\qquad c_*=\frac{K}{J_H}.
\]
\begin{theorem}
Let \(C_c(g)\) be the minimum incremental total cost for testing at
error at most \(0.05\). With \(z=\Phi^{-1}(0.95)\),
\[
 \lim_{g\downarrow0}g^2 C_c(g)
 =\frac{z^2}{\max(J_H,K/c)}
 =9.21217607\ldots\min\{1,c/c_*\}.
\]
Here \(0.0160171<c_*<0.0160174\). Above \(c_*\), direct Hahn is
optimal to leading order. Below it, an optimal design uses only
Ramsey, at two distinct durations. At the threshold both designs tie.
\end{theorem}

\subsection{A constructive design dual}
Assign the design measure by expenditure, not by number of shots.
For expenditure weights \(\xi\) the directional information per unit
cost is
\[
 F_c(\xi,t)=\xi_HJ_H+c^{-1}\int J_b(t)\,d\xi_R(b).
\]
In scaled coordinates \(x=G/g,y=S/g\), the two tangent parameter
sets have \(x\ge1\) and \(x\le-1\), both with \(|y|\le1/4\).
For an opposing pair, set \(d=(x_+-x_-)/2\ge1\) and
\(t=(y_+-y_-)/2\). The squared distance of their standardized
tangent means divided by four is
\(d^2F_c(\xi,t/d)\ge\min F_c\).
Equality is reached at \((x,y)=\pm(1,t)\) for a minimizing \(t\).
All such local pairs are physically feasible for sufficiently small \(g\).
The weak dual gives
\(\sup_\xi\min_t F_c\le\max(J_H,K/c)\).
We next exhibit pure-family designs achieving this bound, including
the active durations that an interior Ramsey design must use.

\subsection{Solving the continuous-duration envelope}
Put \(f(b,t)=\sqrt{I_b}(A_b+B_b t)\), \(k(b)=\partial_t f(b,t)>0\)
for \(b>0\), and \(k_e=k(1/4)=a/\sqrt{e^2-a^2}\).
At \(b=1/4\), \(f=k_e t\).
For \(-1/4\le t\le0\) one has
\[
 f(b,t)=\frac{a b(L-M b)}{2D\sqrt{e^{W(b)}-a^2}},\quad
 L=\frac43+2t\left(\frac43-\frac{16h_1}{3}\right),\quad
 M=\frac{16}{3}-\frac{32h_1t}{3},
\]
where \(W(b)=Pb-Qb^2,\ P=28/3,\ Q=16/3\).
Both \(L,M\) are positive and \(b_0=L/M\le1/4\).
Let \(E=W'/[2(1-a^2e^{-W})]\). On the positive branch
\(b<b_0\), the sign of the logarithmic derivative is the sign of
\(1-b/(b_0-b)-bE\). The last function decreases strictly:
\(bE\) increases, since the sign of its derivative is that of
\((P-4Qb)(e^W-a^2)-a^2b(P-2Qb)^2\). Bounding \(a^2\le1\)
and \(e^W-1\ge W+W^2/2\), its linear term is \(-PQb^2\)
and the quadratic term is at least \(128b^2\); \(PQ=448/9\).
At \(b=0\) the derivative is positive directly. Therefore the
positive maximum is unique, at an interior \(b_+(t)<b_0/2\).
On the negative branch the log-magnitude derivative times \(b\)
is \(1+b/(b-b_0)-bE>0\), because \(bW'\le W\), \(W\le2\)
and \(1-e^{-W}\ge W/(1+W)\) give \(bE\le1.5\).
Thus the unique largest negative magnitude for \(t<0\) is at
\(1/4\).

The positive maximum is a strictly increasing continuous function of
\(t\), since \(k(b)>0\) at any positive maximizer. The negative
magnitude \(-k_e t\) is decreasing. The companion certificate
locates their unique crossing \(t_*\in(-.195470,-.195469)\)
using outward rational signs, so the global envelope has its
minimum there; at \(t\ge0\) the positive maximum only increases.
Let \(b_*=b_+(t_*)\in(.05920,.05921)\).
The two active amplitudes are \(f(b_*,t_*)=-k_e t_*>0\) and
\(f(1/4,t_*)=k_e t_*<0\), giving \(K=k_e^2t_*^2\).
The unique Ramsey-only optimal design puts weight
\[
 \pi_*=\frac{k_e}{k(b_*)+k_e}
\]
at \(b_*\), the rest at \(1/4\). This cancels the direction derivative
at \(t_*\), and the mixture is convex quadratic in \(t\), giving its
minimum exactly \(K\). A single window is either inactive at \(t_*\)
or has nonzero derivative there and cannot attain \(K\).
The direct design attains \(J_H\), completing the dual. The
two-window allocation is about \(0.6262\) at \(\tau\simeq0.4694T\)
and the rest at \(T\). Hahn has constant directional information,
so mixing the two optimal families cannot improve either side of
the crossing, though it also attains the optimum at the crossing.

\subsection{From tangent geometry to actual Bernoulli tests}
For the lower bound choose \((G,S)=\pm(g,t_*g)\) in the physical box
and strip. For an independent shot at setting \(i\), let \(U_i\)
be its ordinary likelihood score along this pair at zero.
All probabilities and their complements are bounded away from
zero, even with varying durations, and the first three derivatives
are uniformly bounded in a fixed local neighborhood. Thus the
single-shot log likelihood ratio is \(2gU_i+O(g^3)\), has
means \(\pm2g^2 J_i+O(g^3)\), and variance \(4g^2J_i+O(g^3)\),
where \(J_i=J_i(t_*)\). If \(g^2 C\) is bounded, the number of
shots is \(O(g^{-2})\) because \(c\) is fixed. Along a subsequence
\(V_g=g^2\sum_i J_i\to V\), the total remainder vanishes.
For \(V>0\) the bounded-increment Lindeberg theorem yields
normal log likelihood with respective means \(\pm2V\) and variance
\(4V\); for \(V=0\), relative entropy tends to zero.
The optimal equal-prior pair error therefore tends to
\(\Phi(-\sqrt V)\). Since \(V_g\le g^2 C\max(J_H,K/c)\), no
cost sequence strictly below the claimed constant achieves the
target worst-case error.

For the Hahn upper, choose the sign by comparing the signed sample
mean to \(\mu_H^0\). Stochastic monotonicity puts each worst error
at its boundary \(G=\pm g\), where the binomial central limit theorem
gives the desired bound at any constant strictly larger than
\(z^2/J_H\).

For the Ramsey upper, allocate \(N\) observations to the two windows
in the fractions \(\pi_j\) above. Put \(d_j=A_j+B_j t_*\) and
\(q_j=\pi_j I_jd_j\). The derivative cancellation gives
\(\sum q_j B_j=0\) and \(\sum q_j A_j=K\).
Classify using the sign of
\[
 \widehat G=K^{-1}\sum_jq_j\,2\log
   \left[\operatorname{clip}(\overline X_j,m/2,1)/\mu_j^0\right],
 \qquad m=a e^{-3/2}.
\]
Here \(W\le2\), \(Q_D\le3\) and actual means lie in \([m,a]\).
Its population functional is exactly \(G\), by the log likelihood
parameterization, including away from the testing boundary.
Clipping and the log give uniformly bounded Lipschitz constants,
so \( \E(\widehat G-G)^2=O(N^{-1})\) throughout the physical box.
Thus along \(|G|/g\to\infty\) the error tends to zero when
\(g^2N\) is of constant order. Along bounded \(|G|/g\), both
means approach their baselines, the clip is inactive with probability
tending to one, and the independent group CLTs give
\(\sqrt N(\widehat G-G)\) asymptotic variance
\(K^{-2}\sum q_j^2/(\pi_j I_j)=1/K\). These two subsequence
arguments prove the composite uniform bound at any
\(g^2N>z^2/K\) bounded away from equality. Multiplying by \(c\)
gives the claimed total cost. This is a cost advantage below the
threshold, not a shot-count advantage: the leading number of
Ramsey shots alone is about \(575g^{-2}\), not \(9.21g^{-2}\).

\section{Adaptive selection under a deterministic hard cost cap}
The leading value in Theorem 2 is unchanged if settings and early
stopping may depend on earlier outcomes, provided that the cost stays
below a deterministic cap on every path. This includes randomization
independent of the parameter and a continuum of allowed Ramsey
durations. The upper bound needs no adaptive protocol.

For the converse fix the same least-favorable pair
\((G,S)=\pm(g,t_*g)\). Include the policy's independent seed in the
initial filtration. Given the recorded past, each next action, including
whether there is a next physical trial, is governed by the same rule
under both laws, so action probabilities cancel from the likelihood.
Pad the stopped experiment to
\(n=\lfloor C/\min(1,c)\rfloor\) slots with zero log-likelihood
increments. For an actual slot write \(J_i=J_{w_i}(t_*)\), and set
\(J_i=0\) on padding. The fixed-settings one-step likelihood expansion
applies conditionally with the same uniform remainders. Under sign
\(\sigma\in\{-1,1\}\), the predictable drift and variance are
\(\sigma 2g^2J_i+O(g^3)\) and \(4g^2J_i+O(g^3)\), and the
increments are bounded by \(O(g)\).
Define the pathwise information and ceiling by
\[
 V_{\rm phys}=g^2\sum_iJ_i,\qquad V_0=g^2 C\max(J_H,K/c).
\]
The design ceiling at \(t_*\) gives \(0\le V_{\rm phys}\le V_0\)
on every path, not only in expectation.

Append hypothetical observations to the complete padded history.
The deficit \(\Delta=V_0-V_{\rm phys}\) is the same measurable
function of that history under both hypotheses. Conditional on
it, append \(m=\lceil1/g\rceil\) independent observations
\(Z_j\sim{\cal N}(\sigma\sqrt{\Delta/m},1)\).
Their conditional log-density ratios are \(2\sqrt{\Delta/m}\,Z_j\),
including the common density at \(\Delta=0\). This defines a genuine
binary experiment with the original transcript as its marginal.
It is not a protocol an observer can implement. These new increments
supply conditional drift \(\sigma 2\Delta\) and conditional variance
\(4\Delta\) in total. Along \(V_0\to V<\infty\), the accumulated
physical error is \(O(ng^3)=o(1)\); thus augmented predictable drift
and variance converge pathwise, uniformly, to \(\sigma2V\) and \(4V\).
The physical centered jumps tend to zero. The conditional fourth
moments of centered auxiliary jumps sum to at most \(48V_0^2/m\),
which verifies the conditional Lindeberg condition for them.
The martingale central limit theorem gives augmented log likelihood
\({\cal N}(\sigma2V,4V)\) in the limit for \(V>0\).
For \(V=0\) the augmented pair's relative entropy tends to zero,
using the same drift bound.

The optimal equal-prior augmented pair risk tends to
\(\Phi(-\sqrt{V})\). Extra observations cannot raise this optimal
risk, so that limit is a lower bound for the original worst-case
composite risk. Therefore no budget strictly below
\(z^2/\max(J_H,K/c)\) in scaled leading units achieves \(0.05\).
The predetermined tests from Theorem 2 give the upper bound.
This extension says nothing about expected-cost-only stopping or
an exact finite-gap break-even price under unequal costs.

\section{Scope and reproduction}
The previous calibration is shared by the compared protocols; it
is neither a prior distribution nor a newly sampled count. Equal
cost admits the finite-cap adaptive comparison of Section 2;
the unequal-price theorem covers adaptive selection under deterministic
hard caps and leading total cost only. No claim is made for exact finite-gap
break-even prices, expected-cost stopping, unknown contrast or
marginals, non-Gaussian noise, real-time device overhead, or
full logical fidelity.

The companion verifier encloses the unique positive critical point
by derivative signs at the two rational endpoints for \(t_*\), then
encloses the crossing over the resulting intervals. It uses integer
square root intervals and a degree-24 rational Taylor bound for
the exponential on \([0,2]\), not a sampled-duration optimization.
Its certified bounds on \(b_*,t_*\) yield the stated price bracket.
A separate continuum enclosure with simpler interval boxes gives
\(0.01601<c_*<0.01605\) as an independent check.

\enlargethispage{1\baselineskip}
\paragraph{Data availability.} No new empirical data are used. The source and the supplied supplementary numerical-verification scripts accompany the manuscript.
\paragraph{AI disclosure.} This work was developed under the author's direction with extensive assistance from generative AI in mathematical research and manuscript preparation. The AI assistant contributed to the mathematical arguments and drafted most of the manuscript.

\end{document}